\pdfoutput=1
\documentclass[12pt]{article}
\usepackage[letterpaper,top=0.90in,bottom=0.90in,left=1.09in,right=1.09in,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,booktabs,tabularx,fancyhdr}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{ink}{HTML}{173452}
\definecolor{sea}{HTML}{00675F}
\definecolor{rust}{HTML}{A53721}
\definecolor{pale}{HTML}{EDF4F6}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={What Can a Compiler Prove About a Monte Carlo Simulation? Formal Verification of Ising and Spin-Glass Algorithms with Rattle},pdfauthor={Yan Ru Pei},pdfkeywords={Ising model, spin glasses, Monte Carlo, formal verification, Rattle, cluster algorithms, detailed balance}}
\newcommand{\mean}{\overline H}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\topic}[1]{\par\medskip\noindent{\sffamily\bfseries\color{ink}#1}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\pin}{a2d846ab266f3bdb8ed3fd0130047cad348b35ce}
\newcommand{\repo}{https://github.com/PeaBrane/peapods}
\newcommand{\src}[2]{\href{\repo/blob/\pin/experiments/rattle/#1}{\texttt{#2}}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\versiondoi}{10.5281/zenodo.25581885}
\newcommand{\shownumber}{\ifx\versiondoi\empty\mbox{}\else\href{https://doi.org/\versiondoi}{\texttt{https://doi.org/\versiondoi}}\fi}
\begin{document}
\thispagestyle{plain}
\noindent{\small\bfseries\sffamily\color{sea}COMPUTATIONAL PHYSICS \quad / \quad PREPRINT \quad / \quad 23 DECEMBER 2026}
\par\medskip\noindent{\color{ink}\rule{\linewidth}{0.9pt}}
\begin{flushleft}
{\LARGE\bfseries\color{ink}What Can a Compiler Prove About a\\[2pt] Monte Carlo Simulation?\par}
\smallskip
{\Large\color{ink}Formal Verification of Ising and Spin-Glass Algorithms with Rattle\par}
\medskip
{\large Yan Ru Pei} \hspace{1em}{\small\href{https://orcid.org/0000-0002-6999-3691}{ORCID 0000-0002-6999-3691}}\\[2pt]
{\small\shownumber}
\end{flushleft}
\topic{Abstract}
A Monte Carlo code can reproduce a reference trajectory and still sample the wrong equilibrium law. We study this distinction in three Rattle programs derived from the Peapods Ising simulator. Compiler-checked contracts connect a seeded single-spin sweep to global energy and magnetization, characterize the component flipped by a Wolff move, and compare a two-replica cluster traversal with a functional specification. The last program checks a conditional identity for fixed bond colors. We test its limits on a frustrated four-site loop. Two searches agree on the joint distribution of cluster masks both before and after a deliberate change to one activation cutoff. Exact enumeration shows that the change shifts the stationary mean energy per replica from $-6/5$ to $-1134/841$. A separate calculation measures the effect of rounding the two cutoffs at six precisions. These finite examples distinguish reproducibility, observable accounting and equilibrium sampling. The contracts cover the experimental programs. They leave the production Rust implementation and general detailed balance for the lazy two-replica sampler unverified.


\section{An error that leaves every spin intact}
Imagine tracking the energy of a spin system by adding the change after each accepted move. The code uses the right acceptance probability but adds half the change to its accumulator. Every spin can match the reference at every step. If the run begins at energy $H_0$, the reported energy at time $t$ is $(H_0+H_t)/2$. Its within-run variance is one quarter of the intended variance. A heat capacity inferred from those fluctuations would inherit that factor.

This is a deliberate fault in a test program. The lesson is practical. To check the energy, one can count bonds independently. To check which random word a move uses, one needs a convention for advancing the generator. To check an equilibrium average, one needs a probability law. A comparison that answers one of these questions may be silent about the others.

\newpage
\section{What is being checked?}
The setting is Peapods, a Rust simulator of lattice spin systems~\cite{peapods}. We use small, separately built programs so that each comparison has an explicit mathematical object. A useful precedent for asking what a simulation test actually measures is the observation of Ferrenberg, Landau and Wong~\cite{hidden} that correlations in a random number generator could spoil Wolff estimates. Here we isolate a different source of error by replacing the generator with an exhaustive list of draws in one experiment.

\topic{A contract for a piece of code}
Rattle~\cite{rattle} accepts Rust-like code together with specifications. A \code{requires} clause describes valid calls. An \code{ensures} clause describes an obligation on the returned value and the final memory. In a checked build, a proof in AnTT discharges obligations generated for the program's intermediate representation. The proof can refer to the old contents of a mutable array even when the program overwrites it. For a total function the proof also has to account for termination.

The following is pseudocode for two obligations of the sweep. The second gives a separate way to detect a missed draw even when a reference implementation and a fast implementation both make the same spin decisions.
\begin{center}
\begin{minipage}{0.94\linewidth}\small
\begin{verbatim}
requires  len(spins) = width * height
ensures   result.H = sum_over_forward_bonds(spins.new, J)
ensures   result.rng = advance(initial_rng,
                         N * sweeps + (random_start ? N : 0))
\end{verbatim}
\end{minipage}
\end{center}
\noindent A proof of the resulting obligations inherits the model of the program. In particular, the translation from source to the intermediate representation is trusted. A mistaken specification can also pass. We describe the contracts accepted in the recorded builds and the tests that probe their interpretation. This manuscript has had no independent proof audit.

\begin{table}[h]
\centering\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}X@{}}
\toprule
Program & Object compared & What remains outside the comparison\\
\midrule
\code{seeded} & A pure sequential recurrence and final global sums & Conversion of a real temperature into the input weight\\
\code{wolff} & Least connected component and weighted counts of events & Independence of the bit stream and normalization over all events\\
\code{cmr} & Two searches, flip masks and an identity for fixed colors & Probability that lazy sampling realizes each coloring\\
\bottomrule
\end{tabularx}
\caption{Three interfaces in the checked programs. The production Rust simulation and the timed multi-system kernel are separate artifacts.}
\end{table}

\newpage
\section{A sweep from a seed to global observables}
Take a periodic $w\times h$ rectangle, $w,h\geq 3$, with $N=wh\leq 2^{24}$. Spins $s_i$ are $\pm1$ and couplings $J_{ij}$ are $-1,0,1$. A zero removes a bond. Each site owns its right and down bonds. With this convention,
\[
 H(s)=-\sum_i s_i(J_{i,R(i)}s_{R(i)}+J_{i,D(i)}s_{D(i)}),
 \qquad M(s)=\sum_i s_i .
\]
The field $h_i=\sum_{j\sim i} J_{ij}s_j$ involves four bonds. Flipping $s_i$ changes $H$ by $2s_i h_i$ and $M$ by $-2s_i$. The gain variable in the code is $g=-s_i h_i$. Thus the change in physical energy on acceptance is $-2g$. Rejection changes neither sum.

\begin{figure}[h]
\centering
\begin{tikzpicture}[x=1.13cm,y=.88cm,font=\small\sffamily]
\foreach \y in {0,1,2}{
 \foreach \x in {0,1,2,3,4}{
  \draw[gray!65] (\x-.44,\y-.44) rectangle (\x+.44,\y+.44);
  \pgfmathtruncatemacro{\j}{10-5*\y+\x}
  \ifnum\j<7\fill[sea!16] (\x-.425,\y-.425) rectangle (\x+.425,\y+.425);\fi
  \node at (\x,\y) {\j};
 }}
\draw[ink,very thick] (1.56,.56) rectangle (2.44,1.44);
\draw[sea,very thick,-{Stealth}] (1.1,1.25) -- (1.87,1.25);
\draw[ink,-{Stealth}] (2,0.55) -- (2,.19);
\draw[ink,-{Stealth}] (2.43,1) -- (2.8,1);
\draw[ink,-{Stealth}] (2,1.81) -- (2,1.45);
\node[anchor=west,align=left,text=ink] at (5.1,1.92) {Before visiting $i=7$};
\node[anchor=west,align=left] at (5.1,1.03) {Shaded sites have been visited.\\The cache holds $s_6$ after its update.};
\node[anchor=west,align=left] at (5.1,-.20) {At $i=5$, the left neighbor was site 9.\\The cache then held site 4.};
\end{tikzpicture}
\caption{Row order on a $5\times3$ torus. Arrows indicate bond ownership around the current site. At a row boundary, a valid cached spin can belong to the wrong bond.}
\end{figure}

\topic{A statement that remains true halfway through}
Just before visit $i$, the mutable buffer agrees with a functional reference after $i$ decisions of this sweep. The running deltas equal the differences of the two global sums on this mixed configuration and the configuration at the start of the pass. The bounds $|\Delta H|\leq 8i$ and $|\Delta M|\leq 2i$ control the signed arithmetic. The cache is useful inside a row. The first column must read across the seam.

\begin{center}
\begin{minipage}{0.92\linewidth}\small
\begin{verbatim}
left = spins[i-1] if i % w != 0 else spins[i+w-1]
field = J_left * left + other_three_contributions
if draw < threshold(-spins[i] * field):
    delta_H += 2 * spins[i] * field
    delta_M -= 2 * spins[i]
    spins[i] = -spins[i]
\end{verbatim}
\end{minipage}
\end{center}
\noindent This pseudocode writes the cached value as an array access and makes the order of the two increments explicit. Only four forward-bond terms can change, two owned by $i$ and two by its neighbors. Reindexing the latter terms is where periodic geometry enters the proof. An extent of two would identify the left and right neighbors. The distinct-neighbor argument uses the lower bounds on both dimensions.

\newpage
\subsection{Which random word belongs to a site?}
The input includes a realization seed, a system index, a flag for random initialization, a rule, an integer $Q\in[0,65536]$ and an unsigned 32-bit sweep count $m$. The program derives a four-word state from seed and index. Random initialization consumes $N$ words. A supplied initial state consumes none. The energy reference starts \emph{after} initialization.

Each visit uses one word, including a Metropolis move accepted with certainty~\cite{metropolis}. Let $D=2^{62}$ denote the number of possible draw values. For $x=(Q/65536)^{|g|}$, with $x=1$ at $g=0$, set
\[
 a=\begin{cases}x&g<0,\\1&g\geq0,\end{cases}
 \qquad
 c(g)=\begin{cases}
 \lfloor Da\rfloor&\text{Metropolis},\\
 \lfloor Da/(1+x)\rfloor&\text{Gibbs}.
 \end{cases}
\]
A draw $u\in\{0,\ldots,D-1\}$ accepts exactly when $u<c(g)$. The largest power needed is four, so scaling by $2^{64}$ represents all the powers exactly. The implementation builds the row using integer arithmetic. The contract starts with $Q$. The choice of $Q$ to approximate a physical $e^{-2\beta}$ is a separate calculation.

\topic{A missing draw can hide in an accepted flip}
Suppose the next two draw values are 3 and 1 on a toy four-value scale. A certain first move accepts in either implementation. If the second cutoff is 2, spending the first draw makes the second move accept. Saving the first draw makes it reject. Checking only the first spin cannot distinguish the two execution histories.

The \src{sweep/src/main.rt}{seeded} contract compares the final spins and the four returned words with a pure recurrence. It also relates the output generator to the input advanced by $Nm+N\mathbf{1}_{\mathrm{random}}$ steps and checks both final sums and both accumulated changes. The claim includes $m=0$ and every value through $2^{32}-1$. Equality to an advanced state is a deterministic statement. It gives no statistical guarantee about the sequence of words.

\topic{The smallest positive weight}
Even exact agreement with the integer table can lose a transition of the intended model. At $Q=1$ an uphill Metropolis move with $g=-4$ has unrounded probability $2^{-64}$. Multiplication by $D$ and flooring give zero. The distinction between a real probability and its implemented cutoff becomes particularly useful when a cluster algorithm needs two related probabilities.

\newpage
\section{A Wolff move and its reverse}
A single-cluster update~\cite{wolff} poses a stronger graph question than safe indexing. Given a seed and an active bond mask, did the search flip \emph{exactly} the sites that the seed can reach? Periodic boundaries and missing bonds make a cluster's size alone a poor test.

The \src{wolff/src/main.rt}{wolff} program assigns a draw to each of $2N$ forward slots. A present bond opens if it is satisfied ($J_{ij}s_is_j>0$) and its draw is below the common cutoff $p$. The queue stores discovered sites. Its inverse map assigns each discovered site its one-based rank. A site with rank zero is absent. The proof uses two properties of the returned set $C$.
\begin{enumerate}
\item $C$ contains the seed and is closed under open bonds. A search that misses an open branch fails this test.
\item Every closed set containing the seed contains $C$. A search that adds an unrelated island fails this test even if the island is itself closed.
\end{enumerate}
Every newly discovered site inherits the second property from its parent. The first property holds for the part of the queue already examined. Four checks per site give the decreasing bound $4N-c$ for cursor $c$. Counting down from four times the current queue length would fail when the queue grows.

\topic{Why a crossing edge is the decisive case}
Only edges with precisely one endpoint in $C$ change their interaction. Each such edge must be closed. Give a satisfied or absent edge weight $D$ and an unsatisfied present edge weight $D-p$. On a present crossing edge, the product of weight and number of closing draws is
\[
 \underbrace{D(D-p)}_{\text{satisfied before}}
 =\underbrace{(D-p)D}_{\text{unsatisfied after}} .
\]
All other factors stay fixed. The same seed and mask select the same component on reversal. In \src{wolff/proofs/Lib.antt}{detailed\_balance}, for any common finite list of valid seed, mask and component records, the corresponding draw multiplicities $A$ obey
\[
 W(s)A(s,u)=W(u)A(u,s).
\]
Here $W$ multiplies the edge weights and $A(s,u)$ counts records taking $s$ to $u$ with their draw multiplicities. For one valid record per seed and mask, independent uniform draws and a uniform seed give a common divisor $ND^{2N}$. This interpretation supplies the complete list and the sampling law. The checked identity takes the list as input. At $p=D$ even positive total weight can fail on a frustrated graph.

\newpage
\section{Two colors and two searches}
For a pair of spin configurations on the same bonds, let $t$ count the replicas satisfying a present edge. The Chayes--Machta--Redner (CMR) representation~\cite{cmr,mns} uses blue edges when $t=2$ and red edges when $t=1$. Writing $q=e^{-2\beta}$ for unit bonds, the ideal activation probabilities are $1-q^2$ and $1-q$, respectively~\cite[Sec.~II.B]{mns}. No edge opens when $t=0$.

The Peapods move uses one seed. Its blue component $B$ is contained in its grey component $G$, which follows both colors. First flip both replicas on $B$. Then flip the replicas selected by the bits of $k\in\{1,2,3\}$ on $G$. At $k=3$ the two operations cancel on $B$. The recorded number of moved sites counts sites whose final pair changed.

\begin{figure}[h]
\centering
\begin{tikzpicture}[font=\small\sffamily,x=1.85cm,y=1.45cm]
\foreach \x/\y/\n/\s in {0/1/0/{++},1/1/1/{+-},2/1/2/{+-},0/0/3/{++},1/0/4/{++}}{
 \coordinate (v\n) at (\x,\y);
 \ifnum\y=1\node[above=3.2mm] at (v\n) {$\s$};\else\node[below=3.2mm] at (v\n) {$\s$};\fi
}
\draw[ink,very thick] (v0)--node[left]{blue} (v3);
\draw[rust,very thick,dashed] (v0)--node[below]{red} (v1);
\draw[ink,very thick] (v1)--node[below]{blue} (v2);
\draw[gray,thick,dotted] (v3)--node[above]{$J=-1$} (v4);
\foreach \n in {0,1,2,3,4} \node[draw=ink,fill=white,circle,minimum size=6mm] at (v\n) {\n};
\node[text=ink,anchor=west,align=left] at (2.5,.55) {Seed 0, both cutoffs equal to $D$\\[3pt]
$B=\{0,3\}$, \quad $G=\{0,1,2,3\}$\\[3pt]
For $k=3$ only sites 1 and 2 move.};
\end{tikzpicture}
\caption{A five-site test inside a diluted $3\times3$ torus. The signs beside each vertex give its two initial spins. Solid and dashed bonds have positive coupling. The dotted bond remains closed.}
\end{figure}

\topic{Why a red-only second search fails}
In Figure 2 the edge from 0 to 1 is red. Once the search reaches site 1, it must also consider the blue edge to site 2. Conversely, retrying every blue edge after the first flip would make the initially unsatisfied negative bond from 3 to 4 appear eligible. That edge has already been ruled out. The correct second search distinguishes a step leaving $B$ from a step starting outside $B$.

The functional reference evaluates the second phase after the first flip. The implementation leaves both spin arrays untouched until the end. Flipping both replicas at one endpoint preserves single satisfaction. An unvisited neighbor during the second search is outside $B$. These facts allow the implementation to test the original spins. The checked postconditions compare both masks, draw counts, final generator state, spin arrays and move count with the reference, given the seed, $k$, cutoffs and four input words.

For example, this clause from \src{cmr/src/main.rt}{cmr} connects the two counts to the final state. Here \code{result.0} and \code{result.1} count draws in the blue and grey searches. The suffixes \code{old} and \code{new} refer to the same mutable buffer before and after the call.
\begin{center}
\small\ttfamily ensures words \{ rng.new $\equiv$ specs.skip rng.old (result.0 + result.1) \}
\end{center}

\newpage
\section{Where the balance argument stops}
For a present edge use integer cutoffs $p$ for blue and $r$ for red, each between zero and $D$. The three possible satisfaction counts give the following local factors.
\begin{table}[h]
\centering
\begin{tabular}{@{}ccrrrr@{}}
\toprule
$t$ & Weight & Closed draws & Blue draws & Red draws & Weight $\times$ closed draws\\
\midrule
2 & $D$ & $D-p$ & $p$ & 0 & $D(D-p)$\\
1 & $D-r$ & $D-r$ & 0 & $r$ & $(D-r)^2$\\
0 & $D-p$ & $D$ & 0 & 0 & $(D-p)D$\\
\bottomrule
\end{tabular}
\caption{Integer edge factors in the CMR calculation. The weights agree up to scale with $1,q,q^2$ if both ideal probabilities are exactly represented.}
\end{table}

A closed edge may change rows under a flip. All three entries in the last column coincide precisely when
\begin{equation}\label{eq:cuts}
                     (D-r)^2=D(D-p).
\end{equation}
An occupied edge must stay on one side of the grey boundary. A blue edge must additionally stay on one side of the blue boundary. For a red edge that crosses the blue boundary, flipping both spins at one endpoint exchanges which replica satisfies the edge. It remains singly satisfied. Thus compatible occupied edges preserve the factors needed for reversal.

The \src{cmr/src/main.rt}{flux} clause specializes this calculation to $D=2^{62}$ and the spins actually produced by the move. For a supplied compatible coloring it compares the product of weights times draw counts in both directions under~\eqref{eq:cuts}. To infer general detailed balance from this clause one would still have to relate the probability of each coloring to the two lazy searches. These searches omit many draws. Further, two floating-point expressions rounded separately need not obey~\eqref{eq:cuts}.

For example, replace the 62-bit draw by a two-bit draw. At $D=4$, $p=3$, $r=2$ the three closed products are $4,4,4$. Lowering only $r$ to 1 changes the middle product to 9. This edit preserves the interpretation of each cutoff as a count of integers below it. The relation \emph{between} the cutoffs is what breaks.

\topic{A way to test the missing implication}
We can ask two finite questions without that general argument. Do an eager and a lazy search give the same joint distribution of $(B,G)$ for each input? Does the resulting transition matrix preserve the intended law? A mismatch in the last column of Table 2 by itself answers neither question. Even failure of a symmetry test would leave open whether probability currents cancel in the sum over incoming states. We therefore compute the stationary distribution itself.

\newpage
\section{Exact enumeration on a frustrated square}
Use the four active sites $0,1,4,3$ of a $3\times3$ torus, in cyclic order. In this figure signs denote couplings. All other couplings are zero. The five isolated sites are fixed and never chosen as seeds. The negative edge makes it impossible to satisfy the full cycle. Each replica has either one or three unsatisfied edges and energy $-2$ or $+2$, with eight configurations at each energy.

\begin{figure}[h]
\centering
\begin{tikzpicture}[font=\small\sffamily,x=1.6cm,y=1.1cm]
\foreach \x/\y/\n in {0/1/0,1/1/1,1/0/4,0/0/3}\coordinate(v\n) at (\x,\y);
\draw[ink,very thick] (v3)--node[left]{$+$}(v0)--node[above]{$+$}(v1)--node[right]{$+$}(v4);
\draw[rust,very thick,dashed] (v3)--node[below]{$-$}(v4);
\foreach \n in {0,1,3,4} \node[circle,draw=ink,fill=white,minimum size=6mm] at (v\n) {\n};
\node[align=left,anchor=west] at (1.8,.5) {Uniform active seed, uniform $k\in\{1,2,3\}$\\[3pt]
$2^4\times2^4=256$ initial pairs\\[3pt]
$4^4=256$ four-draw tapes at $D=4$};
\end{tikzpicture}
\caption{The equilibrium test. Unlike Figure 2 this graph has a cycle. Each edge receives an independent draw in the eager calculation. The lazy search reads a prefix of a tape.}
\end{figure}

The observable is $\mean=(H(s)+H(\tau))/2$ for replicas $s,\tau$. The two-replica target $\pi_q$ is the product of the two Boltzmann laws. The energy levels above give $\mathbb{E}_{\pi_q}\mean=2(q^2-1)/(q^2+1)$. Here $q$ is the desired ratio per additional unsatisfied edge. We hold it fixed when perturbing the implementation.

\topic{A control that passes the comparison}
At $q=1/2$ and $D=4$, choose $(p,r)=(3,2)$, then change only $r$ to 1. For each input pair, active seed and $k$, the test counts joint masks for every tape. One path takes graph closures with a fixed draw per edge. The other uses the executable body of the Rattle traversal compiled by rustc after removing annotations and replacing the generator with a tape. It consumes a draw only when needed. The two histograms agree for both cutoff pairs. This comparison pools tapes only within each fixed input, seed and flip choice. It does not require a tape to make the same cluster in both implementations.

For $(3,2)$ every one of the twelve seed and flip choices gives symmetric weighted transition counts. For $(3,1)$ the symmetry check already fails at seed 0 and $k=1$ using the weights of Table 2. These latter weights have also changed. For a direct physical comparison we use the original Boltzmann target and average over seed and $k$ in both experiments.

\newpage
\subsection{The stationary mean changes}
Let $P$ be the transition matrix with the uniform choices in Figure 3. In the eager calculation, sum all binary activation masks. An open edge with cutoff $c$ contributes $c$ counts and a closed one contributes $D-c$. For each input pair the counts sum to $12D^4$ including seed and flip choices. Every cutoff used here allows all bonds to close. In that event $B=G$ is a singleton and a suitable $k$ flips either replica alone. This connects all 256 states. The stationary law $\mu$ is unique.

We solve for rational masses, then check positivity, normalization and all 256 equations of $\mu P=\mu$ by integer or rational arithmetic. At $D=4$, both candidate laws are checked again with the lazy code using all tapes. For the matched control the result is exactly $\pi_{1/2}$. The altered control gives
\[
  \mathbb{E}_{\mu}\mean=-\frac{1134}{841},\qquad
  \mathbb{E}_{\pi_{1/2}}\mean=-\frac65,\qquad
  \text{difference}=-\frac{624}{4205}.
\]
Thus the two implementations agree even in the case with the wrong stationary mean. The deliberate error is large enough to see without a long simulation.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}rllrr@{}}
\toprule
Bits & $q$ & Cutoff choice & Energy error & Total variation\\
\midrule
2 & $1/2$ & Matched & 0 & 0\\
2 & $1/2$ & Red reduced by one & $-0.148395$ & $0.157467$\\
\midrule
2  & $2/3$ & Nearest & $+0.08516$ & $0.03603$\\
4  & $2/3$ & Nearest & $-0.02615$ & $0.01380$\\
8  & $2/3$ & Nearest & $+1.344\times10^{-3}$ & $5.932\times10^{-4}$\\
16 & $2/3$ & Nearest & $-6.376\times10^{-6}$ & $3.382\times10^{-6}$\\
32 & $2/3$ & Nearest & $+8.012\times10^{-11}$ & $3.539\times10^{-11}$\\
62 & $2/3$ & Nearest & $+7.462\times10^{-20}$ & $3.296\times10^{-20}$\\
\bottomrule
\end{tabular}
\caption{Stationary minus target mean energy per replica and $\tfrac12\sum_x|\mu(x)-\pi_q(x)|$. Decimals are rounded from the exact fractions in the supplement.}
\end{table}

For the last six rows set $D=2^b$ and independently round $D(1-q^2)$ and $D(1-q)$ to nearest integers. Only the eager model is evaluated in those rows. Its energy error changes sign, and at 62 bits the effect is very small. The ideal rational input avoids any rounding of an exponential. The last row therefore estimates neither the error of the Rust temperature conversion nor the bias of a larger spin glass.

\newpage
\section{Which failures were actually caught?}
For a negative control, the proof harness changes one line in a disposable copy and requires the checked build to fail at an expected obligation. There are 22 such changes across the four targets. They exercise hand-selected failure modes. They give no estimate of the fraction of naturally occurring faults that a verifier would find.

\begin{table}[h]
\centering\small
\begin{tabularx}{\linewidth}{@{}lrX@{}}
\toprule
Target & Rejected & Examples\\
\midrule
Local contracts & 1 & Return half the interaction change.\\
Sweep & 6 & Use a cache across a row boundary, rotate the generator incorrectly or omit the Gibbs denominator.\\
Wolff & 7 & Insert a site twice, change a threshold tie or miscount crossing energy.\\
CMR & 8 & Follow only red edges, sample blue twice, charge a draw on a skip or alter the red factor in the specification.\\
\bottomrule
\end{tabularx}
\caption{Recorded build rejections. A failed obligation alone need not imply a wrong physical prediction. The examples include edits to specifications.}
\end{table}

\topic{A call boundary changes the trajectory}
Reviewing the Rust implementation and writing regression tests uncovered three additional issues. The first arose when a snapshot fell due during a replica Monte Carlo step that did not construct the requested graph. The next CMR update was supposed to supply it. Splitting the run at that point lost the pending request. With statistics disabled the next update could take a lazy search path instead of building the full graph. That altered which words were drawn and could change the spins. The repair carries the pending request across calls with the same snapshot interval.

\topic{Small positive temperatures}
The second issue concerned the order in which a blue activation rate was computed. When the coupling and temperature were scaled down together, an intermediate single-precision division could overflow even though their ratio stayed fixed. The repair widens the calculation on overflow. In the third issue, a generic Metropolis path multiplied an infinite rate by a zero field, suppressing flips whose energy cost was exactly zero. The fallback moves a factor of two onto the field.

Review and failing Rust tests identified these defects. No Rattle contract rejected the production source. The distinction matters for deciding where to put future contracts. In particular, the first example requires a specification of persistent state across simulation calls. A correct isolated cluster move cannot supply it.

\newpage
\section{What did the separate speed experiment show?}
The benchmark uses a tuned multi-system kernel on x86-64 Linux. It measures a different program from the functional proofs. The same kernel source was compiled by rustc and Rattle. A second baseline invokes the corresponding Peapods production sweep. The timed runs used checked Rattle builds. All three paths matched the common outputs in 576 trajectory prefixes and 72 transformed cases. The test supplies common tables and stream inputs. The three-dimensional cases lie outside the two-dimensional proofs.

\begin{table}[h]
\centering\small
\begin{tabular}{@{}rrlrrr@{}}
\toprule
Lattice & Systems & Rule & $T$ & vs.\ rustc & vs.\ Peapods\\
\midrule
$64^2$  & 1 & Metropolis & 0.70 & 1.334 & 1.233\\
$64^2$  & 4 & Gibbs      & 2.27 & 1.125 & 1.168\\
$128^2$ & 1 & Gibbs      & 1.25 & 1.336 & 1.231\\
$128^2$ & 4 & Metropolis & 4.00 & 1.097 & 1.160\\
$16^3$  & 1 & Gibbs      & 0.70 & 1.350 & 1.147\\
$16^3$  & 4 & Metropolis & 2.27 & 1.058 & \textbf{1.016}\\
$32^3$  & 1 & Metropolis & 1.25 & 1.356 & 1.196\\
$32^3$  & 4 & Gibbs      & 4.00 & 1.128 & 1.087\\
\bottomrule
\end{tabular}
\caption{Upper bounds on the median ratio of incremental times, tuned Rattle divided by each baseline. The acceptance limit was 1.03. Lower is better.}
\end{table}

Each case ran on one logical CPU of a single cloud worker. The 24 rounds used all orders of four executables, including the original Rattle kernel. In each round a prefix time was subtracted from a long-run time for each executable. The ratio of these differences compares the cost of 14,680,064 additional attempted flips. The twentieth smallest of 24 paired ratios gives a one-sided upper bound using a sign test with Bonferroni correction for 16 comparisons at nominal family confidence 95\%, assuming independent rounds within each case. Only one comparison passed. Production timings predate the fixes in Section 8.

With Rust 1.90.0 targeting musl, the stripped static binaries occupied 203,576 bytes for Rattle and 434,776 bytes for rustc. For cold application builds in three fresh containers with compiler and library inputs available, median compile-and-link times were 0.387 seconds for direct Rattle with proofs off and 1.336 seconds for optimized rustc without fat link-time optimization. With the benchmark's fat link-time optimization rustc took 3.678 seconds. Empty Bazel caches including library setup gave 30.981 seconds for Rattle. Build order was fixed and the OS page cache uncontrolled. These measurements support a smaller standalone artifact on this setup. We retained the Rust production path.

\newpage
\section{What to check in the next simulator}
The most useful contract in the sweep compares an incrementally updated quantity with a sum over the final configuration. It survives changes to the cache layout. In the cluster code, a second characterization of the desired set excludes a search that closes every branch but includes a disconnected island. Both checks give a maintainer a way to change an implementation without changing what counts as a correct answer.

For equilibrium the crucial design choice was to keep the target distribution fixed while varying the sampler. A comparison of traversals sharing the same cutoffs could not reveal the error. A small system whose transition probabilities fit in exact arithmetic supplied a distinct test. A general argument for lazy CMR would have to account for the unexamined edge variables and justify summing the fixed-color identity. Extending such an argument to floating-point parameters would require a separate analysis of the induced probabilities. Neither the pilot nor the four-site comparison gives a mixing-time guarantee.

\appendix
\section{Checking the stationary mean by hand}
For the altered control $(D,p,r)=(4,3,1)$ the following positive masses have common denominator 67,280. Each row is indexed by the unordered counts of unsatisfied edges in the two replicas. A replica with one unsatisfied edge marks it. A replica with three unsatisfied edges marks its sole satisfied edge. Entries give mass numerators \emph{per spin pair}.
\begin{center}\small
\begin{tabular}{@{}crrrr@{}}
\toprule
Counts & Same mark & Different marks & States with same mark & Other states\\
\midrule
$(1,1)$ & 1296 & 576 & 16 & 48\\
$(1,3)$ & 64 & 144 & 32 & 96\\
$(3,3)$ & 81 & 36 & 16 & 48\\
\bottomrule
\end{tabular}
\end{center}
For each ordered choice of marks and defect counts, there are two orientations per replica. The middle row also permits interchanging the counts. The first row carries total numerator $16(1296)+48(576)=48{,}384$ and the last $16(81)+48(36)=3{,}024$. Their respective energies per replica are $-2$ and $+2$. The middle row has zero mean across replicas. Substitution gives $-1134/841$.

The solver allows different masses for marks separated by one or two edges. It solves eight representative balance equations plus normalization in nine variables. No symmetry assumption is needed for accepting the answer, since the expanded vector must satisfy every state equation. The second check accumulates incoming mass directly from the tape-driven traversal. That check shares the graph and flip convention with the solver.

\newpage
\section{Reproduction and source map}
The archived programs, input definitions and exact fractions are in the public Peapods revision below. Paths in the table start at \code{experiments/rattle/}. The supplement contains the manuscript source and an MIT-licensed snapshot of the pilot. The full repository at the stated revision is needed for tests that extract Rust code.

\begin{center}
\href{\repo/tree/\pin/experiments/rattle}{\small\ttfamily\pin}
\end{center}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}X@{}}
\toprule
Item & Reproduction source or recorded observation\\
\midrule
Table 1, Figure 1 & \src{sweep/src/main.rt}{sweep/src/main.rt}, paired with \code{specs/} and \code{proofs/}. The diagram illustrates row order.\\
Sections 4--6, Figure 2, Table 2 & \src{wolff/proofs/Lib.antt}{wolff/proofs/Lib.antt}, \src{cmr/src/main.rt}{cmr/src/main.rt} and \src{cmr/specs/Lib.antt}{cmr/specs/Lib.antt}.\\
Figure 3, Table 3, Appendix A & \src{cmr/equilibrium.py}{cmr/equilibrium.py}, \src{results/equilibrium.csv}{results/equilibrium.csv} and \src{cmr/tests/matrix.rs}{cmr/tests/matrix.rs} via \code{test\_cmr.py}.\\
Table 4, Rust issues & \src{driver.py}{driver.py} and \src{results/pilot.json}{results/pilot.json}. See fixes \href{\repo/commit/d96c75b}{\code{d96c75b}} and \href{\repo/commit/84db50f}{\code{84db50f}}.\\
Table 5, sizes, builds & \src{compare.py}{compare.py}, \src{driver.py}{driver.py} and \src{results/pilot.json}{results/pilot.json}. The \src{results/README.md}{results guide} defines the column order.\\
\bottomrule
\end{tabularx}
\end{center}

\topic{Two local checks}
From the repository root, with a Python 3.10 or later interpreter and rustc available, the following commands reproduce the rational table and run the two CMR tests.
\begin{center}
\begin{minipage}{0.99\linewidth}\small
\begin{verbatim}
python3 experiments/rattle/cmr/equilibrium.py
python3 -B -m unittest experiments.rattle.test_cmr
\end{verbatim}
\end{minipage}
\end{center}
The first command uses only the standard library. The second includes 5,000 replay cases against extracted traversal code with supplied seed sites, flip choices and cutoffs. It substitutes checked indexing and a separate generator implementation. The recorded proof checks used Rattle revision \code{3237c1496}, an x86-64 Linux compiler and Bazel. The \src{README.md}{pilot guide} lists the separate build commands, prerequisites and checksums. Proof checking and the historical cloud benchmark are unnecessary for the rational calculation.

\topic{Use of AI}
OpenAI Codex assisted with implementation, proof development, test design, analysis, and drafting the manuscript.

\end{document}